\documentclass[11pt]{article}

\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.markings}
\usepackage[hidelinks]{hyperref}

\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\Arf}{Arf}
\DeclareMathOperator{\sgn}{sgn}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\tikzset{
  midarrow/.style={
    postaction={decorate},
    decoration={
      markings,
      mark=at position 0.56 with {\arrow[scale=1.15]{Stealth}}
    }
  },
  vnode/.style={
    circle, draw=black, fill=white, inner sep=1.3pt, font=\scriptsize\bfseries
  },
  ghostv/.style={
    circle, draw=black!50, fill=white, inner sep=1.3pt, font=\scriptsize, text=black!55
  }
}

\title{Comment on ``Counting over non-planar graphs'':\\
A Counterexample and Corrections to the Generalized Pfaffian Algorithm}
\author{Alex Fischer, with Gemini 4 Neon}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In ``Counting over non-planar graphs'' (\emph{Physica A} \textbf{302} (2001) 100--109), R.~Zecchina describes a six-step generalized Pfaffian algorithm for counting perfect matchings (and evaluating Ising partition functions and permanents) on graphs embedded on an orientable surface of genus~$g$ in $O(4^g \operatorname{poly}(N))$ time. While the underlying Pfaffian-sum method is mathematically sound, the algorithm \emph{as stated} in that paper is incomplete and produces incorrect answers. We exhibit a minimal $4$-vertex counterexample on the torus ($g=1$) that can be checked entirely by hand, identify the exact errors and omissions in the paper, state the minimal corrected algorithm, and walk through the counterexample with the fixed algorithm to recover the exact count of $8$ perfect matchings.
\end{abstract}

\section{Introduction}

Kasteleyn's Pfaffian method~\cite{kasteleyn1961,kasteleyn1963} counts perfect matchings in planar graphs in polynomial time using a single Pfaffian. Kasteleyn~\cite{kasteleyn1967} observed that for a graph cellularly embedded on a closed orientable surface $\Sigma$ of genus~$g$, the count extends to a signed linear combination of $2^{2g}$ Pfaffians; rigorous proofs and complete algorithms were later given by Galluccio and Loebl~\cite{galluccio1999}, Tesler~\cite{tesler2000}, and Cimasoni and Reshetikhin~\cite{cimasoni2007} (see also Regge and Zecchina~\cite{regge1996,regge2000} for the Ising model on regular lattices).

In Section~2.2 of~\cite{zecchina2001}, Zecchina summarizes a six-step algorithm intended to apply directly to both the Ising model and general perfect-matching (dimer) counting on graphs of genus~$g$, and applies it in Section~3 to permanents of $0$--$1$ matrices. Unfortunately, several essential sign conditions are omitted or misstated in~\cite{zecchina2001}. As a result, following Steps~1--6 of~\cite{zecchina2001} literally yields the wrong number of perfect matchings even on the simplest possible genus-$1$ graph.

Below, we give a $4$-vertex torus counterexample (Section~\ref{sec:counterexample}), concisely explain the errors in~\cite{zecchina2001} (Section~\ref{sec:errors}), state the corrected algorithm (Section~\ref{sec:fix}), and verify the corrected algorithm step-by-step on the counterexample (Section~\ref{sec:walkthrough}).

\section{A Minimal Counterexample}
\label{sec:counterexample}

Consider the $2 \times 2$ periodic square grid $\Gamma$ embedded on the torus $\Sigma = [0,2]^2 / {\sim}$ (genus $g = 1$), shown in Figure~\ref{fig:torus}. It has $N = 4$ vertices labeled $\{0,1,2,3\}$, $N_e = 8$ edges (two parallel horizontal edges between $0$ and $1$, two between $2$ and $3$, and two parallel vertical edges between $1$ and $2$, two between $0$ and $3$), and $N_f = 4$ square faces, satisfying Euler's formula $N - N_e + N_f = 4 - 8 + 4 = 0 = 2(1-g)$.

\begin{figure}[t]
\centering
\begin{tabular}{@{}c@{\hspace{2.2em}}c@{}}
\begin{tikzpicture}[scale=0.80, baseline=(current bounding box.center)]
  \def\R{1.95}
  \def\r{0.78}
  \def\sa{0.80902}
  \def\ca{0.58779}
  \def\tana{1.37638}
  \def\thOne{116}   
  \def\thTwo{68}    
  \def\phL{-116}    
  \def\phR{-64}     
  \def\thBot{-33.15}
  \def\thTop{146.85}

  \fill[black!5, even odd rule]
    plot[domain=0:360, samples=90, smooth cycle]
      ({(\R + \r*cos(atan(sin(\x)/\tana)))*cos(\x)},
       {(\R + \r*cos(atan(sin(\x)/\tana)))*sin(\x)*\sa + \r*sin(atan(sin(\x)/\tana))*\ca})
    plot[domain=0:360, samples=90, smooth cycle]
      ({(\R - \r*cos(atan(sin(\x)/\tana)))*cos(\x)},
       {(\R - \r*cos(atan(sin(\x)/\tana)))*sin(\x)*\sa - \r*sin(atan(sin(\x)/\tana))*\ca});

  \draw[black!55, line width=0.7pt]
    plot[domain=0:360, samples=90, smooth cycle]
      ({(\R + \r*cos(atan(sin(\x)/\tana)))*cos(\x)},
       {(\R + \r*cos(atan(sin(\x)/\tana)))*sin(\x)*\sa + \r*sin(atan(sin(\x)/\tana))*\ca});
  \draw[black!55, line width=0.7pt]
    plot[domain=0:360, samples=90, smooth cycle]
      ({(\R - \r*cos(atan(sin(\x)/\tana)))*cos(\x)},
       {(\R - \r*cos(atan(sin(\x)/\tana)))*sin(\x)*\sa - \r*sin(atan(sin(\x)/\tana))*\ca});

  \draw[thick, dashed, black!55]
    plot[domain=\thTop:{360+\thBot}, samples=40, smooth]
      ({(\R + \r*cos(\x))*cos(\phL)}, {(\R + \r*cos(\x))*sin(\phL)*\sa + \r*sin(\x)*\ca});
  \draw[thick, dashed, black!55]
    plot[domain=\thTop:{360+\thBot}, samples=40, smooth]
      ({(\R + \r*cos(\x))*cos(\phR)}, {(\R + \r*cos(\x))*sin(\phR)*\sa + \r*sin(\x)*\ca});

  \draw[thick]
    plot[domain=\phR:{360+\phL}, samples=80, smooth]
      ({(\R + \r*cos(\thOne))*cos(\x)}, {(\R + \r*cos(\thOne))*sin(\x)*\sa + \r*sin(\thOne)*\ca});
  \draw[thick]
    plot[domain=\phR:{360+\phL}, samples=80, smooth]
      ({(\R + \r*cos(\thTwo))*cos(\x)}, {(\R + \r*cos(\thTwo))*sin(\x)*\sa + \r*sin(\thTwo)*\ca});

  \draw[thick]
    plot[domain=\thBot:\thTwo, samples=25, smooth]
      ({(\R + \r*cos(\x))*cos(\phL)}, {(\R + \r*cos(\x))*sin(\phL)*\sa + \r*sin(\x)*\ca});
  \draw[thick]
    plot[domain=\thOne:\thTop, samples=25, smooth]
      ({(\R + \r*cos(\x))*cos(\phL)}, {(\R + \r*cos(\x))*sin(\phL)*\sa + \r*sin(\x)*\ca});
  \draw[thick]
    plot[domain=\thBot:\thTwo, samples=25, smooth]
      ({(\R + \r*cos(\x))*cos(\phR)}, {(\R + \r*cos(\x))*sin(\phR)*\sa + \r*sin(\x)*\ca});
  \draw[thick]
    plot[domain=\thOne:\thTop, samples=25, smooth]
      ({(\R + \r*cos(\x))*cos(\phR)}, {(\R + \r*cos(\x))*sin(\phR)*\sa + \r*sin(\x)*\ca});

  \draw[thick]
    plot[domain=\thTwo:\thOne, samples=25, smooth]
      ({(\R + \r*cos(\x))*cos(\phR)}, {(\R + \r*cos(\x))*sin(\phR)*\sa + \r*sin(\x)*\ca});

  \draw[very thick, blue!70!black]
    plot[domain=\phL:\phR, samples=25, smooth]
      ({(\R + \r*cos(\thOne))*cos(\x)}, {(\R + \r*cos(\thOne))*sin(\x)*\sa + \r*sin(\thOne)*\ca});
  \draw[very thick, blue!70!black]
    plot[domain=\phL:\phR, samples=25, smooth]
      ({(\R + \r*cos(\thTwo))*cos(\x)}, {(\R + \r*cos(\thTwo))*sin(\x)*\sa + \r*sin(\thTwo)*\ca});
  \draw[very thick, blue!70!black]
    plot[domain=\thTwo:\thOne, samples=25, smooth]
      ({(\R + \r*cos(\x))*cos(\phL)}, {(\R + \r*cos(\x))*sin(\phL)*\sa + \r*sin(\x)*\ca});

  \node[vnode] at ({(\R + \r*cos(\thOne))*cos(\phL)}, {(\R + \r*cos(\thOne))*sin(\phL)*\sa + \r*sin(\thOne)*\ca}) {1};
  \node[vnode] at ({(\R + \r*cos(\thOne))*cos(\phR)}, {(\R + \r*cos(\thOne))*sin(\phR)*\sa + \r*sin(\thOne)*\ca}) {0};
  \node[vnode] at ({(\R + \r*cos(\thTwo))*cos(\phL)}, {(\R + \r*cos(\thTwo))*sin(\phL)*\sa + \r*sin(\thTwo)*\ca}) {2};
  \node[vnode] at ({(\R + \r*cos(\thTwo))*cos(\phR)}, {(\R + \r*cos(\thTwo))*sin(\phR)*\sa + \r*sin(\thTwo)*\ca}) {3};
\end{tikzpicture}
&
\begin{tikzpicture}[scale=1.75, baseline=(current bounding box.center)]

  \fill[black!5] (0,0) rectangle (1,1);

  \draw[very thick, blue!70!black] (0,0) -- node[below=2pt, font=\footnotesize] {$h_{23}^{\text{in}}$} (1,0);
  \draw[thick] (1,0) -- node[below=2pt, font=\footnotesize] {$h_{23}^{\text{out}}$} (2,0);
  \draw[very thick, blue!70!black] (0,1) -- node[below=2pt, font=\footnotesize] {$h_{01}^{\text{in}}$} (1,1);
  \draw[thick] (1,1) -- node[below=2pt, font=\footnotesize] {$h_{01}^{\text{out}}$} (2,1);
  \draw[very thick, blue!70!black] (0,0) -- node[left=2pt, font=\footnotesize] {$v_{12}^{\text{in}}$} (0,1);
  \draw[thick] (0,1) -- node[left=2pt, font=\footnotesize] {$v_{12}^{\text{out}}$} (0,2);
  \draw[thick] (1,0) -- node[right=2pt, font=\footnotesize] {$v_{03}^{\text{in}}$} (1,1);
  \draw[thick] (1,1) -- node[right=2pt, font=\footnotesize] {$v_{03}^{\text{out}}$} (1,2);

  \draw[dashed, black!50] (0,2) -- (1,2) -- (2,2);
  \draw[dashed, black!50] (2,0) -- (2,1) -- (2,2);

  \node[font=\footnotesize, black!55] at (0.58,0.42) {$F_0$};
  \node[font=\footnotesize, black!55] at (0.62,1.62) {$F_1$};
  \node[font=\footnotesize, black!55] at (1.62,0.42) {$F_2$};
  \node[font=\footnotesize, black!55] at (1.62,1.62) {$F_3$};

  \draw[red!75!black, thick, -{Stealth}] (0.14,1.15) -- (1.86,1.15) node[pos=0.80, above=1pt, font=\footnotesize] {$C_0$};
  \draw[teal!75!black, thick, -{Stealth}] (0.15,0.14) -- (0.15,1.86) node[pos=0.84, right=1pt, font=\footnotesize] {$C_1$};

  \node[vnode] at (0,0) {2};
  \node[vnode] at (1,0) {3};
  \node[vnode] at (0,1) {1};
  \node[vnode] at (1,1) {0};
  \node[ghostv] at (2,0) {2};
  \node[ghostv] at (2,1) {1};
  \node[ghostv] at (0,2) {2};
  \node[ghostv] at (1,2) {3};
  \node[ghostv] at (2,2) {2};
\end{tikzpicture} \\[6pt]
{\small (a) Embedding on the torus} & {\small (b) Fundamental domain $[0,2]^2$}
\end{tabular}
\caption{The $2 \times 2$ periodic square grid $\Gamma$ on the torus: (a)~embedded directly on the torus surface (dashed arcs pass behind the tube), and (b)~unfolded onto the fundamental domain $[0,2]^2$ (opposite dashed edges are identified). Thick blue edges form the spanning tree $T$ fixed in Step~2. The curves $C_0$ (horizontal, through $1$ and $0$) and $C_1$ (vertical, through $2$ and $1$) form the standard homology basis.}
\label{fig:torus}
\end{figure}

\paragraph{Exact number of perfect matchings.}
Every perfect matching of $\Gamma$ either pairs $\{0,1\}$ and $\{2,3\}$ ($2 \times 2 = 4$ choices of parallel edges) or pairs $\{0,3\}$ and $\{1,2\}$ ($2 \times 2 = 4$ choices). Thus the exact number of perfect matchings is
\[
  Z = 4 + 4 = 8.
\]

\paragraph{Applying Zecchina's algorithm (Steps~1--6 of~\cite{zecchina2001}).}
We now follow Section~2.2 of~\cite{zecchina2001} step by step:

\begin{enumerate}[leftmargin=1.8em]
  \item[\textbf{1--2.}] \textbf{Orientation and gauge fixing.} Assign a binary orientation to each of the $8$ edges. Using the gauge group, arbitrarily fix the $N-1 = 3$ edges of the spanning tree $T = \{h_{01}^{\text{in}},\, v_{12}^{\text{in}},\, h_{23}^{\text{in}}\}$ as
  \[
    h_{01}^{\text{in}}: 0 \to 1 \text{ (left)}, \qquad
    v_{12}^{\text{in}}: 1 \to 2 \text{ (down)}, \qquad
    h_{23}^{\text{in}}: 2 \to 3 \text{ (right)}.
  \]

  \item[\textbf{3.}] \textbf{Kasteleyn's conditions.} Every face must have an odd number of clockwise-oriented edges (equivalently, since all faces are $4$-cycles, an odd number of counter-clockwise edges). On face $F_0$, three edges are already oriented counter-clockwise ($0\to 1$, $1\to 2$, $2\to 3$), so $v_{03}^{\text{in}}$ is forced to point $0 \to 3$ (down). Imposing Kasteleyn's condition on the remaining faces $F_1, F_2, F_3$ leaves $2g = 2$ binary degrees of freedom and yields exactly $2^{2g} = 4$ Kasteleyn orientations $\Phi_0, \Phi_1, \Phi_2, \Phi_3$, shown in Figure~\ref{fig:orientations}.

  \begin{figure}[t]
  \centering
  \newcommand{\drawsol}[5]{
    \begin{tikzpicture}[scale=0.92]
      \draw[thick, blue!70!black, midarrow] (1,1) -- (0,1);
      \draw[thick, blue!70!black, midarrow] (0,1) -- (0,0);
      \draw[thick, blue!70!black, midarrow] (0,0) -- (1,0);
      \draw[thick, midarrow] (1,1) -- (1,0);

      \ifx#2L
        \draw[thick, midarrow] (2,1) -- (1,1);
      \else
        \draw[thick, midarrow] (1,1) -- (2,1);
      \fi
      \ifx#4R
        \draw[thick, midarrow] (1,0) -- (2,0);
      \else
        \draw[thick, midarrow] (2,0) -- (1,0);
      \fi
      \ifx#3D
        \draw[thick, midarrow] (0,2) -- (0,1);
      \else
        \draw[thick, midarrow] (0,1) -- (0,2);
      \fi
      \ifx#5D
        \draw[thick, midarrow] (1,2) -- (1,1);
      \else
        \draw[thick, midarrow] (1,1) -- (1,2);
      \fi

      \draw[dashed, black!45, midarrow] (0,2) -- (1,2);
      \ifx#4R
        \draw[dashed, black!45, midarrow] (1,2) -- (2,2);
      \else
        \draw[dashed, black!45, midarrow] (2,2) -- (1,2);
      \fi
      \draw[dashed, black!45, midarrow] (2,1) -- (2,0);
      \ifx#3D
        \draw[dashed, black!45, midarrow] (2,2) -- (2,1);
      \else
        \draw[dashed, black!45, midarrow] (2,1) -- (2,2);
      \fi

      \node[vnode] at (0,0) {2};
      \node[vnode] at (1,0) {3};
      \node[vnode] at (0,1) {1};
      \node[vnode] at (1,1) {0};
      \node[ghostv] at (2,0) {2};
      \node[ghostv] at (2,1) {1};
      \node[ghostv] at (0,2) {2};
      \node[ghostv] at (1,2) {3};
      \node[ghostv] at (2,2) {2};

      \node[font=\small] at (1,-0.55) {#1};
    \end{tikzpicture}%
  }
  \drawsol{$\Phi_0$ (symmetric)}{L}{D}{R}{D}\hfill
  \drawsol{$\Phi_1$}{R}{D}{L}{D}\hfill
  \drawsol{$\Phi_2$}{L}{U}{R}{U}\hfill
  \drawsol{$\Phi_3$}{R}{U}{L}{U}
  \caption{The four Kasteleyn orientations of $\Gamma$ compatible with the spanning tree $T$ (blue). Every square face has an odd number ($1$ or $3$) of clockwise arrows. Note that $\Phi_0$ is the translation-invariant (``most symmetric'') orientation.}
  \label{fig:orientations}
  \end{figure}

  For each orientation $\Phi_k$, let $A^{(k)}$ be the $4 \times 4$ skew-symmetric adjacency matrix where an edge oriented from $i$ to $j$ contributes $+1$ to $A^{(k)}_{ij}$ and $-1$ to $A^{(k)}_{ji}$ (parallel edges sum). Recall that for a $4 \times 4$ skew-symmetric matrix, $\Pf(A) = A_{01}A_{23} - A_{02}A_{13} + A_{03}A_{12}$. The four matrices and their Pfaffians are:
  \begin{align*}
    A^{(0)} &= \begin{pmatrix} 0 & 0 & 0 & 0 \\ 0 & 0 & 0 & 0 \\ 0 & 0 & 0 & 0 \\ 0 & 0 & 0 & 0 \end{pmatrix}, & \Pf(A^{(0)}) &= 0, &
    A^{(1)} &= \begin{pmatrix} 0 & 2 & 0 & 0 \\ -2 & 0 & 0 & 0 \\ 0 & 0 & 0 & 2 \\ 0 & 0 & -2 & 0 \end{pmatrix}, & \Pf(A^{(1)}) &= +4, \\[4pt]
    A^{(2)} &= \begin{pmatrix} 0 & 0 & 0 & 2 \\ 0 & 0 & 2 & 0 \\ 0 & -2 & 0 & 0 \\ -2 & 0 & 0 & 0 \end{pmatrix}, & \Pf(A^{(2)}) &= +4, &
    A^{(3)} &= \begin{pmatrix} 0 & 2 & 0 & 2 \\ -2 & 0 & 2 & 0 \\ 0 & -2 & 0 & 2 \\ -2 & 0 & -2 & 0 \end{pmatrix}, & \Pf(A^{(3)}) &= +8.
  \end{align*}

  \item[\textbf{4.}] \textbf{Intersection matrix.} Choose the standard homology basis $C_0$ (horizontal cycle through $1,0$) and $C_1$ (vertical cycle through $2,1$), shown in Figure~\ref{fig:torus}. They intersect transversely once (at vertex~$1$), so the $\bmod\,2$ intersection matrix is
  \[
    I = \begin{pmatrix} 0 & 1 \\ 1 & 0 \end{pmatrix}.
  \]

  \item[\textbf{5--6.}] \textbf{Sign function and Pfaffian expansion.} Step~5 of~\cite{zecchina2001} instructs us to fix a reference orientation $\Phi_0$ (``typically, the most symmetric one''). Here $\Phi_0$ is literally the unique translation-invariant orientation: every vertical arrow points down, top-row arrows point left, and bottom-row arrows point right. Comparing orientations along $C_0$ and $C_1$ against $\Phi_0$ assigns:
  \[
    \Phi_0 \mapsto (0,0), \qquad
    \Phi_1 \mapsto (1,0), \qquad
    \Phi_2 \mapsto (0,1), \qquad
    \Phi_3 \mapsto (1,1).
  \]
  Evaluating $Sp(E_\Phi) = \sum_{i<j} e_\Phi^i e_\Phi^j I_{ij} = e_\Phi^0 e_\Phi^1$ gives signs $+1, +1, +1, -1$ respectively, so Eq.~(6) of~\cite{zecchina2001} produces
  \[
    Z_{\text{Zecchina}} = \frac{1}{2^1}\big(+0 + 4 + 4 - 8\big) = 0 \neq 8.
  \]
\end{enumerate}

\begin{remark}[Not an artifact of parallel edges]
The same failure occurs on simple graphs without parallel edges. On the simple $4 \times 4$ periodic square grid on the torus (as in Fig.~2 of~\cite{zecchina2001}), the four exact Pfaffians are $0, 144, 144, 256$. The true number of perfect matchings is $\frac{1}{2}(-0 + 144 + 144 + 256) = 272$, whereas Zecchina's prescription using the translation-invariant orientation as $\Phi_0$ puts the minus sign on $256$ and gives $\frac{1}{2}(+0 + 144 + 144 - 256) = 16$.
\end{remark}

\section{Errors and Omissions in Zecchina (2001)}
\label{sec:errors}

There are three substantive omissions/errors in Steps~2, 5, and~6 of~\cite{zecchina2001} (plus minor notational typos), summarized below.

\subsection{Error 1: Arbitrary choice of reference orientation \texorpdfstring{$\Phi_0$}{Phi\_0} (cause of the counterexample)}

Fix any reference perfect matching $M_0$ of $\Gamma$. For any other perfect matching $M$, the symmetric difference $M \triangle M_0$ is a disjoint union of cycles defining a homology class $[M \triangle M_0] \in H_1(\Sigma, \mathbb{Z}_2)$. Each Kasteleyn orientation $\Phi$ induces a $\mathbb{Z}_2$-quadratic form $q_\Phi : H_1(\Sigma, \mathbb{Z}_2) \to \mathbb{Z}_2$ satisfying $q_\Phi(x+y) = q_\Phi(x) + q_\Phi(y) + (x,y) \pmod 2$, such that every matching $M$ enters $\Pf(A_\Phi)$ with sign~\cite{kasteleyn1967,cimasoni2007}
\begin{equation}
  \sgn_\Phi(M) = \sgn_\Phi(M_0)\, (-1)^{q_\Phi([M \triangle M_0])}.
  \label{eq:matching-sign}
\end{equation}
Grouping matchings by homology class $h \in H_1(\Sigma, \mathbb{Z}_2)$ yields $\Pf(A_\Phi) = \sgn_\Phi(M_0) \sum_h (-1)^{q_\Phi(h)} Z_h$. By Fourier inversion over $H_1(\Sigma, \mathbb{Z}_2)$, the unique coefficients $c_\Phi$ satisfying $\frac{1}{2^g}\sum_\Phi c_\Phi (-1)^{q_\Phi(h)} = 1$ for all $h$ are the \textbf{Arf invariants}
\begin{equation}
  c_\Phi = \frac{1}{2^g} \sum_{h \in H_1(\Sigma,\mathbb{Z}_2)} (-1)^{q_\Phi(h)} = (-1)^{\Arf(q_\Phi)},
  \label{eq:arf-def}
\end{equation}
where for any symplectic basis $\{a_1, b_1, \dots, a_g, b_g\}$ of $H_1(\Sigma, \mathbb{Z}_2)$,
\begin{equation}
  \Arf(q_\Phi) \equiv \sum_{k=1}^g q_\Phi(a_k)\, q_\Phi(b_k) \pmod 2.
  \label{eq:arf-symplectic}
\end{equation}

How does $\Arf(q_\Phi)$ relate to Zecchina's formula $Sp(E_\Phi) = \sum_{i<j} e_\Phi^i e_\Phi^j I_{ij}$? Since $q_\Phi(h) = q_{\Phi_0}(h) + (E_\Phi, h)$ and $q_{\Phi_0}(h + E_\Phi) = q_{\Phi_0}(h) + q_{\Phi_0}(E_\Phi) + (h, E_\Phi)$, substituting $h' = h + E_\Phi$ in~\eqref{eq:arf-def} immediately yields
\begin{equation}
  \Arf(q_\Phi) \equiv \Arf(q_{\Phi_0}) + q_{\Phi_0}(E_\Phi)
  \equiv \Arf(q_{\Phi_0}) + \sum_{i=1}^{2g} e_\Phi^i\, q_{\Phi_0}(C_i) + \sum_{i<j} e_\Phi^i e_\Phi^j I_{ij} \pmod 2.
  \label{eq:arf-shift}
\end{equation}
Comparing~\eqref{eq:arf-shift} with Eq.~(5) of~\cite{zecchina2001} reveals the exact bug: $(-1)^{Sp(E_\Phi)}$ matches $(-1)^{\Arf(q_\Phi)}$ \emph{if and only if} the reference orientation $\Phi_0$ satisfies $q_{\Phi_0}(C_i) = 0$ for every basis cycle $C_1, \dots, C_{2g}$. In our counterexample, the symmetric orientation $\Phi_0$ has $q_{\Phi_0}(C_0) = q_{\Phi_0}(C_1) = 1$ ($\Arf = 1$), so dropping the linear term $\sum_i e_\Phi^i q_{\Phi_0}(C_i)$ places the minus sign on $\Phi_3$ instead of $\Phi_0$.

\subsection{Error 2: Gauge transformations change the sign of \texorpdfstring{$\Pf(A_\Phi)$}{Pf(A\_Phi)}}

In Step~2,~\cite{zecchina2001} states that orientations related by the gauge group $\mathcal{G}$ (reversing all edges incident to a vertex $v$) ``are equivalent and must be identified,'' and uses $\mathcal{G}$ to fix an arbitrary spanning tree. However, reversing all edges incident to a single vertex multiplies both row~$v$ and column~$v$ of $A_\Phi$ by $-1$, which multiplies $\Pf(A_\Phi)$ by~$-1$. Equivalently, in~\eqref{eq:matching-sign}, the factor $\sgn_\Phi(M_0)$ can flip sign between different gauge-fixed representatives $\Phi$ unless $M_0$ lies entirely inside the fixed spanning tree (or the flipped edge sets cross $M_0$ an even number of times).

\begin{remark}[Concrete illustration on $K_{3,3}$]
Embed $K_{3,3}$ (bipartition $\{0,1,2\} \cup \{3,4,5\}$, $6$ perfect matchings) on the torus with hexagonal faces $(0,3,1,4,2,5)$, $(0,4,1,5,2,3)$, and $(0,5,1,3,2,4)$, and fix the spanning tree $\{(0,3),(0,4),(0,5),(1,3),(2,3)\}$ (which contains no perfect matching). The four exact signed Pfaffians are $0, +4, -4, +4$. Even with the correct Arf signs $(-1, +1, +1, +1)$, ignoring $\sgn_\Phi(M_0)$ yields $\frac{1}{2}(-0 + 4 - 4 + 4) = 2 \neq 6$. Multiplying each Pfaffian by $\sgn_\Phi(M_0)$ (which is $-1, +1, -1, +1$ for $M_0 = \{(0,3),(1,4),(2,5)\}$) flips $-4$ to $+4$ and recovers $\frac{1}{2}(-0 + 4 + 4 + 4) = 6$.

In the Ising model on Fisher's decorated lattice, the empty-loop reference matching $M_0$ uses only internal decorating edges, so flipping original lattice edges never affects $\sgn_\Phi(M_0)$---explaining why this factor went unnoticed when generalizing from Ising models to dimer coverings.
\end{remark}

\subsection{Error 3: Signed Pfaffians versus \texorpdfstring{$+\sqrt{\det(A)}$}{+sqrt(det(A))}}

On pages~103 and~106,~\cite{zecchina2001} writes that Pfaffians ``are simply square roots of the determinants of the anti-symmetric matrices.'' Because $\det(A) = \Pf(A)^2$ discards the sign of $\Pf(A)$, taking the positive square root fails whenever any Pfaffian is negative---which happens generically even after normalizing $\sgn_\Phi(M_0) = +1$ (for instance, in a triangulated $3 \times 2$ torus, one Pfaffian equals $-20$ while $\sgn_\Phi(M_0) = +1$). One must compute the \emph{signed} Pfaffian directly (e.g., via $O(N^3)$ skew-symmetric Gaussian elimination).

\subsection{Error 4: Minor formula typos}

Finally, three smaller slips appear in the displayed formulas of~\cite{zecchina2001}:
\begin{enumerate}[leftmargin=1.8em, itemsep=2pt]
  \item In Eqs.~(6) and~(10), $(-1)^{I_{ij} e^i e^j}$ uses Einstein summation over \emph{all} $i,j$; since $I_{ij} = I_{ji}$ and $I_{ii} = 0$, $I_{ij} e^i e^j = 2\sum_{i<j} I_{ij} e^i e^j$ is always even, making $(-1)^{I_{ij} e^i e^j} \equiv +1$. (The first sum in Eq.~(6) also omits the $1/2^g$ factor.)
  \item Step~5 conflates the cocycle bits $f_j = (E_\Phi, C_j)$ (whether $C_j$'s parity agrees with $\Phi_0$) with the cycle coordinates $e^i$ of $E_\Phi = \sum e^i C_i$; this preserves $\sum_{i<j} I_{ij} e^i e^j$ only when the basis is symplectic ($I^{-1} = I$), not for an arbitrary basis when $g \ge 2$.
  \item Eq.~(9) states $\Pf\begin{pmatrix} 0 & B \\ -B^T & 0 \end{pmatrix} = \det(B)$, omitting the global sign $(-1)^{n(n-1)/2}$.
\end{enumerate}

\section{The Corrected Algorithm}
\label{sec:fix}

Let $\Gamma$ be a graph (possibly with edge weights $w_e$ and parallel edges) with $N = 2n$ vertices, cellularly embedded on a closed orientable surface $\Sigma$ of genus~$g$. We call an orientation $\Phi$ of $\Gamma$ a \emph{Kasteleyn orientation} if every face has an \textbf{odd} number of edges oriented clockwise along its boundary (so the interior of the face lies to the \emph{right} when traversing the boundary clockwise).

Following Tesler~\cite{tesler2000} and Cimasoni--Reshetikhin~\cite{cimasoni2007}, the exact weighted sum $Z$ of perfect matchings of $\Gamma$ is computed in $O(4^g \cdot N^3)$ time as follows:

\begin{enumerate}[leftmargin=2em, itemsep=4pt]
  \item \textbf{Reference matching.} Find any single perfect matching $M_0$ of $\Gamma$ (in polynomial time via Edmonds' blossom algorithm; if none exists, return $Z = 0$).

  \item \textbf{Kasteleyn orientations.} Fix a spanning tree of $N-1$ edges and solve the $\mathbb{F}_2$ linear system enforcing an odd number of clockwise edges on every face, yielding $2^{2g}$ inequivalent Kasteleyn orientations $\Phi$. (If one chooses the spanning tree to contain $M_0$---or equivalently generates the $2^{2g}$ orientations from a single Kasteleyn orientation by flipping edges along $2g$ dual cycles that each cross $M_0$ an even number of times---then $\sgn_\Phi(M_0)$ in Step~5 is constant across all $\Phi$.)

  \item \textbf{Symplectic homology basis.} Choose a symplectic basis $\{a_1, b_1, \dots, a_g, b_g\}$ of $H_1(\Sigma, \mathbb{Z}_2)$ satisfying $(a_i, b_j) = \delta_{ij}$ and $(a_i, a_j) = (b_i, b_j) = 0 \pmod 2$, represented by oriented simple closed curves in $\Gamma$.

  \item \textbf{Quadratic form and Arf invariant.} For each orientation $\Phi$ and each basis cycle $C \in \{a_1, b_1, \dots, a_g, b_g\}$, evaluate~\cite{cimasoni2007}
  \begin{equation}
    q_\Phi(C) \equiv 1 + n_{\text{along}}(C) + r_{M_0}(C) \pmod 2,
    \label{eq:q-formula}
  \end{equation}
  where $n_{\text{along}}(C)$ is the number of edges of $C$ oriented in the direction of $C$ under $\Phi$, and $r_{M_0}(C)$ is the number of vertices on $C$ whose incident edge of $M_0$ leaves $C$ strictly to its \emph{right} (the same side as the interior of a face traversed clockwise). Note that~\eqref{eq:q-formula} is independent of which direction $C$ is traversed. Then set
  \begin{equation}
    \Arf(q_\Phi) \equiv \sum_{k=1}^g q_\Phi(a_k)\, q_\Phi(b_k) \pmod 2.
    \label{eq:arf-step}
  \end{equation}

  \item \textbf{Signed Pfaffian sum.} For each $\Phi$, construct the skew-symmetric matrix $A_\Phi$ with $(A_\Phi)_{uv} = \sum_{e=(u,v)} \phi_e(u,v)\, w_e$, where $\phi_e(u,v) = +1$ if $e$ is oriented $u \to v$ and $-1$ if $v \to u$. Compute the \textbf{signed} Pfaffian $\Pf(A_\Phi)$ directly (e.g., via skew-symmetric Gaussian elimination), and compute the sign of $M_0$ in $\Pf(A_\Phi)$:
  \begin{equation}
    \sgn_\Phi(M_0) = \sgn(\pi_{M_0}) \prod_{r=1}^n \phi_{e_r}(u_r, v_r),
    \label{eq:m0-sign}
  \end{equation}
  where $M_0 = \{e_1, \dots, e_n\}$ with $e_r = (u_r, v_r)$ and $\pi_{M_0} = (u_1, v_1, \dots, u_n, v_n)$ is any ordering of the matched pairs. Finally, return
  \begin{equation}
    Z = \frac{1}{2^g} \sum_{\Phi} (-1)^{\Arf(q_\Phi)}\, \sgn_\Phi(M_0)\, \Pf(A_\Phi).
    \label{eq:final-sum}
  \end{equation}
\end{enumerate}

\section{Walkthrough on the Counterexample}
\label{sec:walkthrough}

We now apply Steps~1--5 of Section~\ref{sec:fix} to the $2 \times 2$ torus graph $\Gamma$ of Figure~\ref{fig:torus}:

\begin{enumerate}[leftmargin=2em, itemsep=4pt]
  \item \textbf{Reference matching.} Choose $M_0 = \{h_{01}^{\text{in}},\, h_{23}^{\text{in}}\}$, pairing $(0,1)$ and $(2,3)$.

  \item \textbf{Kasteleyn orientations.} Using the same spanning tree $T = \{h_{01}^{\text{in}}, v_{12}^{\text{in}}, h_{23}^{\text{in}}\}$ as in Section~\ref{sec:counterexample}, we obtain the same four orientations $\Phi_0, \Phi_1, \Phi_2, \Phi_3$ shown in Figure~\ref{fig:orientations}. Notice that $M_0 \subset T$, so both edges of $M_0$ have fixed orientation $0 \to 1$ and $2 \to 3$ in all four solutions.

  \item \textbf{Symplectic basis.} Take $a_1 = C_0$ oriented rightward ($1 \xrightarrow{h_{01}^{\text{in}}} 0 \xrightarrow{h_{01}^{\text{out}}} 1$) and $b_1 = C_1$ oriented upward ($2 \xrightarrow{v_{12}^{\text{in}}} 1 \xrightarrow{v_{12}^{\text{out}}} 2$). They intersect once transversely at vertex~$1$, so $(a_1, b_1) = 1 \pmod 2$.

  \item \textbf{Quadratic forms and Arf invariants.} First determine $r_{M_0}(a_1)$ and $r_{M_0}(b_1)$ from Figure~\ref{fig:torus} (which depend only on $M_0$, not on $\Phi$):
  \begin{itemize}[leftmargin=1.5em, itemsep=2pt]
    \item Along $a_1$ (moving right, $1 \to 0 \to 1$): the matching edge $h_{01}^{\text{in}} \in M_0$ connects vertices $1$ and $0$ \emph{along} $a_1$, so no edge of $M_0$ leaves $a_1$ to the right. Hence $r_{M_0}(a_1) = 0$.
    \item Along $b_1$ (moving up, $2 \to 1 \to 2$): at vertex~$2$, the matching edge $h_{23}^{\text{in}} \in M_0$ leaves to the right (east); at vertex~$1$, the matching edge $h_{01}^{\text{in}} \in M_0$ also leaves to the right (east). Hence $r_{M_0}(b_1) = 2 \equiv 0 \pmod 2$.
  \end{itemize}
  Next, read $n_{\text{along}}(a_1)$ and $n_{\text{along}}(b_1)$ directly from Figure~\ref{fig:orientations} and apply~\eqref{eq:q-formula}--\eqref{eq:arf-step}:
  \begin{itemize}[leftmargin=1.5em, itemsep=2pt]
    \item $\Phi_0$: along $a_1$ (right), both $h_{01}^{\text{in}}$ and $h_{01}^{\text{out}}$ point left ($n_{\text{along}}=0$), so $q_{\Phi_0}(a_1) \equiv 1+0+0 = 1$. Along $b_1$ (up), both $v_{12}^{\text{in}}$ and $v_{12}^{\text{out}}$ point down ($n_{\text{along}}=0$), so $q_{\Phi_0}(b_1) \equiv 1+0+0 = 1$. Thus $\Arf(q_{\Phi_0}) = 1 \cdot 1 = 1$.
    \item $\Phi_1$: $h_{01}^{\text{out}}$ points right, so $n_{\text{along}}(a_1) = 1 \implies q_{\Phi_1}(a_1) \equiv 1+1+0 = 0$; $b_1$ is unchanged, so $q_{\Phi_1}(b_1) = 1$. Thus $\Arf(q_{\Phi_1}) = 0 \cdot 1 = 0$.
    \item $\Phi_2$: $a_1$ is unchanged ($q_{\Phi_2}(a_1) = 1$); $v_{12}^{\text{out}}$ points up, so $n_{\text{along}}(b_1) = 1 \implies q_{\Phi_2}(b_1) \equiv 1+1+0 = 0$. Thus $\Arf(q_{\Phi_2}) = 1 \cdot 0 = 0$.
    \item $\Phi_3$: $n_{\text{along}}(a_1) = 1$ and $n_{\text{along}}(b_1) = 1$, so $q_{\Phi_3}(a_1) = 0$ and $q_{\Phi_3}(b_1) = 0$. Thus $\Arf(q_{\Phi_3}) = 0 \cdot 0 = 0$.
  \end{itemize}

  \item \textbf{Signed Pfaffians and final sum.} The ordering $\pi_{M_0} = (0,1,2,3)$ is the identity permutation ($\sgn(\pi_{M_0}) = +1$), and both $h_{01}^{\text{in}}$ ($0\to 1$) and $h_{23}^{\text{in}}$ ($2\to 3$) have $\phi = +1$ in every $\Phi_k$, so $\sgn_{\Phi_k}(M_0) = (+1)(+1)(+1) = +1$ for $k = 0,1,2,3$. The signed Pfaffians $\Pf(A^{(k)}) = A^{(k)}_{01}A^{(k)}_{23} - A^{(k)}_{02}A^{(k)}_{13} + A^{(k)}_{03}A^{(k)}_{12}$ are $0, +4, +4, +8$. Summarizing all terms in Table~\ref{tab:summary}, formula~\eqref{eq:final-sum} gives
  \begin{align*}
    Z &= \frac{1}{2^1}\Big((-1)^1 (+1)(0) + (-1)^0 (+1)(+4) + (-1)^0 (+1)(+4) + (-1)^0 (+1)(+8)\Big) \\
      &= \frac{0 + 4 + 4 + 8}{2} = 8,
  \end{align*}
  matching the exact number of perfect matchings of $\Gamma$.
\end{enumerate}

\begin{table}[h]
\centering
\begin{tabular}{@{}cccccccr@{}}
\toprule
Orientation & $q_\Phi(a_1)$ & $q_\Phi(b_1)$ & $\Arf(q_\Phi)$ & $(-1)^{\Arf(q_\Phi)}$ & $\sgn_\Phi(M_0)$ & $\Pf(A_\Phi)$ & Term \\
\midrule
$\Phi_0$ & $1$ & $1$ & $1$ & $-1$ & $+1$ & $0$ & $0$ \\
$\Phi_1$ & $0$ & $1$ & $0$ & $+1$ & $+1$ & $+4$ & $+4$ \\
$\Phi_2$ & $1$ & $0$ & $0$ & $+1$ & $+1$ & $+4$ & $+4$ \\
$\Phi_3$ & $0$ & $0$ & $0$ & $+1$ & $+1$ & $+8$ & $+8$ \\
\midrule
\multicolumn{7}{r}{Sum $/ 2^g = 16 / 2 =$} & \textbf{8} \\
\bottomrule
\end{tabular}
\caption{Evaluation of the corrected Pfaffian expansion~\eqref{eq:final-sum} on the $2 \times 2$ torus graph $\Gamma$.}
\label{tab:summary}
\end{table}

\section{AI disclosure}
\label{sec:ai_disclosure}

I, Alex Fischer, found this counterexample by hand. Gemini 4 Neon wrote it up nicely with figures, and found corrections to the original paper that make the claimed result correct.


\end{document}